\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,graphicx}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\expo}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newenvironment{ruledtabular}{}{}
\newenvironment{acknowledgments}{\section*{Acknowledgments}}{}
\begin{document}

\title{Predicting reversals in stripe survival from the placement of local update rates}
\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu, China\\\small ORCID: 0009-0005-7165-0080\\\small \texttt{dairongzhen3@gmail.com}}
\date{}
\maketitle

\begin{abstract}
Exchanging two neighboring update rates on an integer-height lattice can make the survival ordering of the two layouts reverse at least twice as time increases. The two layouts have the same Gibbs distribution, initial stripe ensemble, and set of rates. For every square size, stripe width, and finite inverse temperature in this model, the leading short-time loss is proportional to the product of the rates along the patterned row in the narrower of the stripe and its complement, averaged over initial stripe positions. On longer time scales a model of the two moving edges predicts crossings without fitting, and independent simulations bracket two distinct crossings on a ten-column torus. For a different exchange, a short-time reversal precedes two changes of sign on the activated time scale, giving at least three full-lattice reversals at fixed size and sufficiently low temperature. A criterion based on Poisson arrival times characterizes how many times any bounded continuous survival difference changes sign. Accounting for the time to clear the last slow sites corrects a large early discrepancy and predicts the measured differences at two additional temperatures.
\end{abstract}

\section{Introduction}
On a two-dimensional integer-height lattice, which of two arrangements of the same update rates keeps more stripes from reaching a flat configuration by a given time? In our full-lattice simulations, exchanging two neighboring rates reverses the survival ordering at least twice as time increases, with the same preparation and bath. A layout that increases the chance of early extinction can leave more stripes alive at intermediate times. A mean lifetime alone cannot distinguish those outcomes. Spatially heterogeneous diffusion can produce distinct short-, intermediate-, and long-time first-passage regimes at a fixed mean diffusivity \cite{GodecMetzler}. Here the objects that move through the rate pattern are the two edges of the same prepared stripe.

Crossings also arise when different preparations relax under a common dynamics \cite{LuRaz,Klich,HayakawaTakada}. Multiple crossings occur for entanglement asymmetry following a quantum quench \cite{Chalas}. Changing a boundary coupling or the rates on a reaction network can alter relaxation modes and their weights \cite{TezaBoundary,TezaEigen,Bera,Walker}. Our comparison holds the preparation, observable, temperature, and set of attempt rates fixed. The shortest paths to a flat state give an exact law for the initial loss at any fixed finite inverse temperature. The two moving edges then give a microscopic prediction of the later ordering, which we test in independent full-lattice simulations. On a fixed lattice at sufficiently low temperature, combining the two descriptions produces a third reversal for a second exchange.

Averaging the survival difference at successive arrivals of an independent Poisson process gives a necessary and sufficient test for any specified number of sign changes. At finite temperature, updates of the last slow sites delay flattening after the edges meet. Including this delay corrects a roughly 55-fold underestimate in one early comparison and predicts the difference at two additional temperatures. Both the shortest-path calculation and the edge rates follow from the local update rules, with no fitted parameters.

\section{Lattice dynamics and the first flat state}

On an $L\times L$ square torus let $h_i$ be integer heights, identified under a common integer shift, with energy
\begin{equation}
 E(h)=\tfrac12\sum_{\langle i,j\rangle}(h_i-h_j)^2.
\end{equation}
The sum counts each nearest-neighbor bond once. A single-height update corresponds to a circulation on a plaquette in the electric-field representation \cite{MaggsRossetto,Maggs}. The dynamics allow single updates $h\mapsto h\pm e_i$ and composite updates $h\mapsto h\pm(qe_i-e_{i+\hat x})$, with integer $q\ge3$. For each sign, a move with attempt rate $\rho$ has rate $\rho\min(1,\expo^{-b\Delta E})$, with $b$ the inverse temperature in the energy units above. Composite attempts have rate one and conserve the weighted height residue $I=\sum_x q^x h_{x,0}\pmod M$, where $M=(q^L-1)/(q-1)$. Single-site attempts have rate one away from the patterned row $y=0$ and rate $\gamma_x$ on that row. Single-site updates on that row can change the phase associated with $I$, so the same trajectories can be used to compare phase relaxation with stripe survival. Symmetric attempts ensure the same Gibbs distribution for any pattern of $\gamma_x$ at fixed $b>0$.

Initially $w$ adjacent columns have height one and all other sites have height zero. The stripe wraps around the vertical direction; its left edge is uniform over the $L$ horizontal positions in each layout. Write $\tau_0$ for the first time all heights are equal, and $S_s(t|w)=\Pr_s(\tau_0>t)$ for the survival probability under layout $s$. A trajectory counts as lost at its first visit to a flat configuration, even if thermal updates roughen it again.

On the patterned row we set $\gamma_x=\eta+\gamma$ at four fast sites and $\gamma_x=\eta$ elsewhere. For the main first-passage comparisons $\eta=10^{-4}$, $\gamma=0.1$, $q=4$, and $b=14$. For the original T/U size comparison we use $L=2d+2$ and fast columns
\begin{align}
 T&=\{0,d,2d,2d+1\},\nonumber\\
 U&=\{0,d,2d-1,2d+1\} .
 \label{eq:masks}
\end{align}
Moving the site from $2d-1$ to $2d$ changes which columns a moving edge meets. The two patterns share the same largest spacing between consecutive fast columns, total attempt rate, and Gibbs law.

\paragraph*{Which layout loses stripes first?}
For any $L\geq3$, $1\leq w<L$, $q\geq3$, fixed finite $b\geq0$, and positive finite row rates, set $k=\min(w,L-w)$ and define
\begin{equation}
 M_k(s)=\frac{1}{L}\sum_{x=0}^{L-1}\prod_{j=0}^{k-1}\gamma_{s,x+j}.
 \label{eq:short-time-product}
\end{equation}
Each product covers a possible location of the narrower region on the patterned row, with cyclic indices. In the full lattice,
\begin{equation}
 \begin{aligned}
 1-S_s(t|w)&=(1+\mathbf{1}_{\{2w=L\}})K_{L,k,b}M_k(s)t^{kL}\\
 &\quad+O(t^{kL+1}),
 \end{aligned}
 \label{eq:short-time-loss}
\end{equation}
where $K_{L,k,b}>0$ is common to all layouts. Every shortest route to a flat state changes each site of the narrower region once. At half width either region can be removed. Only two window products can change under an adjacent exchange. With two rates and a fixed number of fast sites, placing the fast sites in a single block maximizes the leading loss. A placement with fast-site counts differing by at most one across length-$k$ windows minimizes it. When two layouts have the same $M_k$, their leading losses coincide. See Sec.~16 of the Supplemental Material \cite{SM} for the proof and the exchange rule.

\begin{figure*}[t]
 \centering
 \includegraphics[width=.97\textwidth]{stripe_survival.pdf}
 \caption{Difference in the probability of avoiding the first flat state. Curves follow from the local update rates via Eq.~\eqref{eq:survival}. Symbols show estimates from full-lattice trajectories at the selected times; bars give simultaneous 95\% intervals within each panel (normal approximation). Positive values favor the first named layout. Panel (b) shows $A_4$ minus $B_4$ for the width-four stripe. The activated time is $u=t\expo^{-b}$, with $b=14$ for the simulations. The inset magnifies the early difference on the $12\times12$ torus.}
 \label{fig:survival}
\end{figure*}

\section{Predicting crossings from the two stripe edges}

The energy of a straight stripe is $L$. An elementary move on either interface can create a pair of corners at energy cost one. A corner pair can spread along a column at zero extra energy. When it completes a turn around the torus, it moves the interface by one column. When the interfaces are close, an excursion involving two columns can destroy the stripe. This activated motion is related to the kink mechanism for stripe escape in kinetic Ising models \cite{Spirin}. At zero temperature, the spin-flip rule and stripe orientation determine which Ising stripes can move \cite{Godreche}. In the integer-height model, the placement of the fast sites changes the probabilities that the excursions succeed. Composite moves have energy cost at least seven on binary height configurations for $q\ge3$, so single-height updates govern the first barrier at energy $L+1$.

Eliminating these excursions gives a finite generator $Q_s$ for position and width, for each layout $s$, with a loss rate to the flat state. Its rates are measured in the activated time $u=t\expo^{-b}$. The off-diagonal elements describe the two interfaces moving by single columns. The loss terms describe stripe disappearance from the narrow ends of the width range. The rates follow from downhill hitting probabilities on the first barrier, as in reversible-chain descriptions of metastability \cite{Bovier,Beltran}. An excursion can return to the starting stripe, shift an edge by one column, or initiate complete flattening. Section~6 of the Supplemental Material gives the construction and a direct check against the complete graph of first-barrier excursions stopped at the first downhill exit. At $L=10$, the complete first-barrier graph for each of T and U has $770\,800$ saddle states, and the vertical-stripe generators from the two calculations agree to within $4.1\times10^{-14}$ per entry.

For the edge model, consider the square sizes $L\geq8$ and widths $2\leq w\leq L-2$. Let $p_w$ assign weight $1/L$ to each left edge $x$ at width $w$ and zero to all other states. With $\mathbf{1}$ the column of ones, the first-barrier prediction at fixed $L$ is
\begin{equation}
 S_s^{\rm edge}(u|w)=p_w^\top \exp(uQ_s){\bf 1},\qquad u=t\expo^{-b}.
 \label{eq:survival}
\end{equation}
There are $L(L-3)$ transient states $(x,j)$, $2\le j\le L-2$, with $j$ the current stripe width. All elements of $Q_s$ come from the local proposals and their probabilities of reaching the next straight stripe or the flat state. Equation~\eqref{eq:survival} therefore gives a survival curve before any finite-temperature trajectory is generated. We subtract the two curves at the same $u$. Three increasing times with strictly alternating signs of the difference suffice for two distinct crossings, by continuity. In full dynamics we test this criterion with simultaneous intervals at the three times.

The longest lifetime alone cannot give this prediction. For $w=3$ on the tori tested here, the edges must first reach a vulnerable width and then lose the stripe. In Eq.~\eqref{eq:survival} this gives $p_3^\top Q_s{\bf 1}=0$ and a first correction $u^2 p_3^\top Q_s^2{\bf 1}/2$. For $L=10$ the two-step loss coefficients $-p_3^\top Q_s^2{\bf 1}/2$ are $3.78716$ (T) and $3.77016$ (U). The first edge move can bring the stripe down to two columns. Which pair remains then sets its loss rate. This gives T the larger early loss (Supplemental Material, Sec.~1). At late times the smallest eigenvalue of $-Q_s$ controls survival. Its coefficient is positive because the initial distribution and $\mathbf{1}$ both overlap the positive slow eigenvector. At intermediate times the weights of other modes matter. For orthonormal eigenvectors $v_{sj}$ and decay rates $\lambda_{sj}$ the weights are $(p_w^\top v_{sj})(v_{sj}^\top{\bf 1})$. We retain all these terms when predicting the intermediate sign.

\subsection{A layout rule for two crossings}\label{sec:two-crossings}
For a three-column stripe the edge model gives a sufficient test without computing a time series. Write $S_s^{\rm edge}(u|3)=1-B_su^2+O(u^3)$ and let $\lambda_s$ be the slowest decay rate. To probe the times between these limits, observe the stripe at an independent exponential time of rate $a$. Its probability of survival at this random time is
\begin{equation}
 G_s(a)=a\,p_3^\top(aI-Q_s)^{-1}{\bf 1}.
 \label{eq:discount}
\end{equation}
Compare layouts A and B with $B_A>B_B$, $\lambda_A>\lambda_B$, and $G_A(a)>G_B(a)$. A then loses more stripes initially and eventually decays faster. Its larger $G(a)$ means that it must have more surviving stripes at some intermediate time, since $G$ averages survival against a strictly positive density. Continuity gives at least two crossings. The criterion applies to the width-three edge model wherever the stated expansion holds. Each strict test supplies three finite observation times with nonzero sign margins. For the fixed square sizes considered here, full-lattice survival converges at those times as $b\to\infty$ (Supplemental Material, Sec.~6), so the same pair crosses at least twice at sufficiently low temperatures.

For a row with four fast columns the following exchange can be recognized by inspection. Read the row cyclically, with 1 for fast and 0 for slow. Move the isolated fast site in $001011$ one step toward the fast pair to form $000111$. Denote the layout after this move by A and the original layout by B. The move creates one extra nearest-neighbor fast pair and one extra consecutive fast triple. The number of fast pairs two columns apart stays fixed. These counts determine the difference $B_A-B_B$ exactly (Supplemental Material, Sec.~2). The position of the fourth fast site and the side length still enter $\lambda$ and $G$. The physical-time result is also local. Only two three-site products change, and, with fast rate $f$ and slow rate $\ell$, their sum increases by $(f-\ell)^2(f+\ell)$. Thus, for any fixed finite $b$, A has lower survival at sufficiently short physical times wherever the fourth fast site lies outside the six sites.

With the six displayed columns fixed, the fourth fast site lies outside that window. A ten-column ring leaves four such positions. For every placement $B_A>B_B$, $\lambda_A>\lambda_B$, and $G_A(0.2)>G_B(0.2)$: the layout after the move is worse early, better in the middle, and worse late. We identified the pattern in the ten-column model, then held the rule, update rates, and exponential observation rate fixed while varying the side length. On sides 11 and 12 all 11 placements satisfy the inequalities; an extension to square sides 13 through 16 adds 34 more [Fig.~\ref{fig:motif}]. On the eight-column ring with the fourth site at column 7 (numbering the six displayed columns 0--5), A has lower survival at every positive time in the edge model. Section~2 of the Supplemental Material gives the all-time bound. The inequalities give a lower bound on the crossing count. For example, on the fifteen-column ring with the fourth fast site at column 9, propagation of the edge model brackets at least four sign changes (Supplemental Material, Sec.~2).

The test also holds when the fast and slow attempts are closer in rate. At $L=10$ and $w=3$ we kept $\gamma=0.1$ and $a=0.2$ and evaluated all four fourth-site positions at seven values of the slow-site attempt rate between $\eta=10^{-4}$ and $10^{-2}$. The three test inequalities held in all 28 evaluations. At $\eta=10^{-2}$, fast sites attempt updates eleven times as often as slow ones, and the interface shift across a fast column is about $5.78$ times as fast as across a slow column. For the fourth site at column 9, the model crossings occur at $u\simeq1.35$ and $10.35$ at this contrast.

\begin{figure*}[t]
\centering
\includegraphics[width=.95\textwidth]{layout_rule.pdf}
\caption{A local exchange and its dependence on square size. (a) Only the third and fourth sites in the displayed window exchange their rates. The fourth fast site lies elsewhere on the cyclic row. (b) Open bars show the number of possible fourth-site positions at each size. Filled bars count those satisfying the sufficient test at $a=0.2$ in the first-barrier model. An unfilled position can still have two crossings; two such examples occur at $L=9$.}\label{fig:motif}
\end{figure*}

\subsection{Counting reversals with a Poisson clock}
The exponential observation in Eq.~\eqref{eq:discount} is the first arrival of an independent Poisson clock. At its $n$th arrival, the mean survival in the edge model is
\begin{equation}
 H_{s,n}(a)=p_w^\top\big[a(aI-Q_s)^{-1}\big]^n\mathbf{1}.
 \label{eq:poisson-observation}
\end{equation}
Successive Poisson arrivals give an exact criterion for the number of reversals. For a bounded continuous survival difference, at least $r$ strict sign changes occur if and only if there is a common rate $a$ and there are $r+1$ increasing arrival indices with alternating mean differences, for each positive integer $r$. Any such finite sequence gives a lower bound, and the mean arrival times describe the times sampled by the clock. The criterion also applies when the leading losses coincide. For instance, the width-three pair with fast columns $\{0,1,3,6\}$ and $\{0,1,3,7\}$ has equal quadratic losses at $L=10$. At $a=10$ the mean differences at arrival indices $10$, $80$, and $7200$ are $+0.149$, $-1.214$, and $+0.761$ percentage points. Section~18 of the Supplemental Material proves the criterion and applies it to the four-reversal and all-time ordered examples.

\subsection{A reversal before the activated time scale}\label{sec:three-crossings}
To construct a pair whose short-time and activated orderings differ, consider a width-four stripe at $L=10$ with fast sites $A_*=\{0,1,2,4\}$ and $B_*=\{0,1,3,4\}$. Write $f=\eta+\gamma$ and $\ell=\eta$. The difference in $M_4$ is $f\ell(f-\ell)^2/10>0$, so $A_*$ has lower survival at sufficiently short physical times at each fixed finite $b$. On the activated time scale, the edge model instead gives $S_{A_*}^{\rm edge}-S_{B_*}^{\rm edge}=0.28197\,u^3+O(u^4)$ at the rates used here. Its differences at $u\in\{4,175,1000\}$ are approximately $+4.127$, $-0.285$, and $+0.126$ percentage points, with strict signs verified by numerical error bounds.

After a downhill exit toward flattening, refilling the two columns would require climbing back over the barrier. At fixed size the zero-temperature clearing time has bounded mean, and uphill moves during this interval become unlikely as $b\to\infty$. The additional time therefore vanishes in activated units. This gives convergence of full-lattice survival at fixed positive $u$ (Supplemental Material, Secs.~6 and 17). The negative short-physical-time difference and the three model signs then imply at least three full-lattice reversals for all sufficiently large finite $b$. The first reversal time tends to zero in activated units as $b\to\infty$ at this fixed size.

\section{Tests in the full lattice dynamics}

\paragraph*{Two reversals for the same stripe.}
For $L=10$, $w=3$, and the T and U patterns of Eq.~\eqref{eq:masks}, the model gives roots at $u=1.588$ and $26.620$. Before simulating the full lattice we selected $u=0.784$, $4.925$, and $460$, for which the predicted T-minus-U survival differences are $-1.17$, $+3.75$, and $-1.98$ percentage points. At the earliest observation U retains more stripes; T leads at the middle observation and loses that advantage in the tail. The slower decay rate of U, $0.002247$ against $0.002682$ for T, fixes the sign of the tail in the reduced dynamics. One starting position makes the intermediate mechanism visible. For a stripe occupying columns 5--7, the two outward moves cross fast columns 4 and 8 in T, while the two inward moves cross slow columns 5 and 7. Moving the fast site from 8 to 7 in U slows expansion and speeds contraction at the right edge. At $u=4.925$ the model predicts survival probabilities of $0.991$ (T) and $0.099$ (U) for this starting position; the simulations give $5948/6000$ and $556/6000$. Starting one column farther right favors U at the same time (measured $1471/6000$ versus $5937/6000$). Averaging over all ten starting positions gives the predicted intermediate advantage of T.

We ran the full integer-height process by continuous-time stochastic simulation \cite{Gillespie}, retaining both single and composite moves. OpenAI GPT-6.2 Sol assisted with simulation-code development and numerical checks (see AI Use Disclosure). For each layout, 60\,000 trajectories were allocated equally across the ten initial positions. The measured differences were $-1.28$, $+3.82$, and $-2.03$ percentage points [Fig.~\ref{fig:survival}]. The simultaneous 95\% intervals bracket two distinct crossings in $(0.784,4.925)$ and $(4.925,460)$, which contain the respective model predictions. Section~3 of the Supplemental Material gives the counts and interval calculations.

\paragraph*{Two exchanges with the same leading loss increment.}
On the same $10\times10$ torus we set $w=4$ and tested layouts $A_4$ and $B_4$ with fast columns $\{0,1,3,6\}$ and $\{0,1,4,6\}$, respectively. We selected this pair using the edge model and tested it with fresh trajectories. Recomputing $Q_{A_4},Q_{B_4}$ without adjusting any rates gives a root at $u=17.52$ and predicts $A_4$-minus-$B_4$ differences of $-4.88$ and $+2.66$ percentage points at $u=2$ and $460$. With 32\,000 trajectories per layout the corresponding observed differences were $-4.78$ and $+2.30$ points, with simultaneous intervals $[-5.25,-4.30]$ and $[1.61,2.99]$. Both predictions for $A_4/B_4$ lie within the measured intervals. At the same width and times for T/U, the model gives $+1.98$ and $-8.41$ points for T minus U. The shared-trajectory comparison described below gives $+2.36$ and $-8.69$ points, with simultaneous intervals $[1.28,3.44]$ and $[-10.08,-7.30]$ (Supplemental Material, Sec.~13). The T/U, $A_4/B_4$, and $A_*/B_*$ exchanges all give the same increase $f\ell(f-\ell)^2/10$ in $M_4$, and hence the same increment in the leading loss coefficient at a given $b$. In each pair the first layout is therefore worse at sufficiently short physical times. Yet at $b=14$ the measured differences for T/U and $A_4/B_4$ have opposite signs at $u=2$, and those two orderings have both reversed at $u=460$. For all three exchanges the changes in the counts of four-site windows with zero through four fast sites are $(0,1,-2,1,0)$.

\paragraph*{Size dependence.}
On a $12\times12$ torus we kept $w=3$ and used the same placement rule: T has fast columns $\{0,5,10,11\}$ and U has $\{0,5,9,11\}$. The $108$-state edge model predicts roots at $u=0.385$ and $26.899$. The early signal is small: at the three times fixed before simulation, $u=0.20$, $3.25$, and $900$, the predicted survival differences are $-0.054$, $+4.725$, and $-1.027$ percentage points. We used six million full-lattice trajectories per layout for the earliest time and an independent set of 24\,000 per layout for the two later times.

The observed differences were $-0.129$, $+4.642$, and $-0.767$ points, with simultaneous 95\% intervals $[-0.163,-0.095]$, $[4.078,5.205]$, and $[-1.320,-0.213]$, respectively. These signs bracket two distinct crossings in $(0.20,3.25)$ and $(3.25,900)$. The model gives the correct ordering at all three times. At the first time its predicted difference lies outside the interval: U's advantage is about $2.4$ times the leading-order prediction. The later two predictions lie inside their intervals. The two crossings persist as the square grows at fixed stripe width and the stripe occupies a smaller fraction of the torus.

\paragraph*{Testing the six-site rule in new trajectories.}
The original T/U comparison accounts for one of the four ten-column placements in the edge model. With the local rule fixed, we simulated one representative of each remaining placement. For the placement adjacent to the fast triple, we simulated the mirror image of the pair shown in Fig.~\ref{fig:motif}(a). The reflection is a symmetry of the edge model; the finite-temperature test uses the actual reflected rate patterns (Supplemental Material, Sec.~5). For each, the measured A-minus-B difference was negative, then positive, then negative at the three times selected in advance. The middle advantages of A were $4.85$, $5.61$, and $3.00$ percentage points. The edge model predicts different crossing times for these placements. The three sampled times in each full-lattice comparison bracket at least two crossings.

We also tested a nonadjacent relocation that satisfied all three inequalities of Sec.~\ref{sec:two-crossings}, a pair for which $\Delta B=0$, and a comparison expected to have opposite signs at two times. For both the nonadjacent pair and the pair with equal initial coefficients the measured signs bracket at least two crossings. Across all six comparisons, the full lattice gave the predicted direction at all 17 specified times, using simultaneous 95\% intervals over that entire set (Supplemental Material, Sec.~5). The largest relative error in magnitude was at the shortest time in the contiguous four-fast-site layout. At $u=0.0233647$ the model predicts $-0.000429$ percentage points, while the measured difference is $-0.02375$ points with interval $[-0.02842,-0.01908]$. The early disadvantage is resolved even though the leading-order calculation underestimates it by a factor of about 55.

We next tested one of the eleven-column predictions and the eight-column counterexample in fresh trajectories at $b=14$, specifying six observation times before simulation. At $L=11$, with the fourth site at column 8, A-minus-B survival was $-0.177$, $+5.013$, and $-2.059$ percentage points. At $L=8$, with the fourth site at column 7, the difference was $-2.885$, $-8.060$, and $-20.280$ points at $u=1,5,15$. All six simultaneous intervals exclude zero. The $L=8$ data confirm the predicted ordering at the three sampled times, consistent with the all-time bound for the limiting generator.

\paragraph*{The time needed to clear the last sites.}
The edge generator counts the stripe as flat when its loss transition occurs. At finite temperature, slow sites that still have to be updated can delay the first flat state. We approximate this time by assigning an independent exponential clock to each slow site in the two columns of the stripe or its complement that are about to clear. This uses the maximum number of slow sites that can remain in those columns. A favorable update of each site has rate $\eta$ in physical time, so its clock has rate $\eta\expo^b$ in activated time. We retain the edge rates and use the clearance time to determine when the trajectory counts as lost. The paths in the two layouts can finish in different columns, so the same set of rates can yield different average delays. Section~7 of the Supplemental Material gives the calculation and its assumptions.

The combined $b=14$ comparison uses the five time points in Fig.~\ref{fig:survival}(a,b), the three in Fig.~\ref{fig:survival}(c), the seventeen in the six-pattern test, and the six on the eleven- and eight-column lattices. These 31 points have the signs predicted by the edge model. The two width-four T/U measurements come from the separate comparison of observables on the same trajectories and are excluded from the 31-point analysis. Five predictions lie outside the simultaneous intervals when all 31 are treated as one family, and all five occur at $u<0.30$. Including the waiting time places all 31 predictions within those intervals and reduces the absolute error at 20 points. We then fixed the predictions for the pair with the largest standardized early discrepancy, with fast columns $A=\{0,1,2,3\}$ and $B=\{0,1,2,4\}$, at the same activated time $u=0.0233647$. Independent samples at $b=13$ and $15$ used five million full-lattice trajectories per layout and temperature. At both temperatures the waiting prediction lies within the measured simultaneous interval, while the instantaneous prediction lies outside it [Table~\ref{tab:clearance}]. 

\begin{table}[t]
\caption{Early survival difference $S_A-S_B$ with instantaneous loss, with the terminal waiting approximation, and in the full lattice, in percentage points. The six-pattern test gives the same $b=14$ estimate. The interval in this table is slightly wider because it covers 31 contrasts rather than 17. The other intervals are simultaneous at 95\% over the two additional-temperature contrasts.}
\label{tab:clearance}
\begin{ruledtabular}
\begin{tabular}{rrrrl}
$b$ & Edge & Waiting & Lattice & Interval \\
\hline
13 & $-0.00043$ & $-0.03377$ & $-0.03468$ & $[-0.03906,-0.03030]$ \\
14 & $-0.00043$ & $-0.02184$ & $-0.02375$ & $[-0.02871,-0.01879]$ \\
15 & $-0.00043$ & $-0.01054$ & $-0.01028$ & $[-0.01588,-0.00468]$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\paragraph*{Comparison with phase relaxation.}
We measured phase correlations and first-flat survival on the same width-four T/U trajectories. The phase variable is $\exp(2\pi\ii m I/M)$, where the integer $m$ specifies how much a given update rotates the phase. The phase tracks the relaxation of a spatially modulated charge. Spatially modulated symmetries occur in a variety of lattice models \cite{Sala,Pace}. Related exponentially modulated charges occur in breakdown, spin-chain, and lattice-gauge models \cite{HuLian,HuHanLian,Delfino,LianBi}. Local breaking can change how dynamical constraints relax \cite{Li,HanChenLake}. For $m=1360$ the phase correlation favors T at $u=2$ and U at $u=460$, as first-flat survival does. For $m=256$ and $1024$ both measured correlations favor T at both times. The Supplemental Material defines the correlation in Sec.~9 and compares the observables in Sec.~13.

\section{Discussion}
The shortest paths from stripe to flat determine the leading survival difference after a rate exchange. For the six-site exchange this ordering is independent of the fourth fast site's position. Later, each edge can visit columns far from the exchange, and the slowest decay mode depends on the whole row. This difference is visible in the two width-four pairs with identical increments in the leading loss: at both shared observation times the two pairs favor opposite layouts. In a third pair, the initial ordering in physical time and the first three activated signs alternate, yielding at least three full-lattice reversals at fixed size and sufficiently low temperature.

The final slow-site updates set when a shrinking stripe actually reaches the flat state. Accounting for unequal delays in the two layouts brings the predictions within the measured simultaneous confidence intervals in the independent tests at $b=13$ and $15$. At fixed equilibrium distribution, preparation, observable, and set of attempt rates, the survival ranking thus depends on when it is measured: the shortest flattening paths set the initial ranking, propagation of the two edges and their slowest decay mode govern the activated regime, and the last slow-site updates control the delay between edge escape and the first flat configuration.

\begin{acknowledgments}
The author received no external funding and declares no conflicts of interest.
\end{acknowledgments}
\paragraph*{AI Use Disclosure.}
At the author's direction, OpenAI GPT-6.2 Sol assisted with exploratory analysis, code development, symbolic and numerical checks, literature searches, plotting, and manuscript drafting and language editing. The author has verified the main conclusions, analytical methods, and computational procedures and takes responsibility for the manuscript and its scientific interpretation.
\paragraph*{Data Availability.}
The rate calculations, trajectory counts, simulation code, and figure data are publicly available in Zenodo \cite{DaiZenodo}.

\clearpage
\begingroup
\section*{Supplemental Material}
\setcounter{section}{0}
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\setcounter{subsection}{0}
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{section}.\arabic{subsection}}\fi
\setcounter{equation}{0}
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\setcounter{figure}{0}
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\setcounter{table}{0}
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\renewcommand{\thesection}{\arabic{section}}

\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\section{Predicting the time to first flattening}
Let $\tau_0$ be the first time the energy reaches zero. A trajectory contributes to survival at activated time $u=t\expo^{-b}$ if $\tau_0>u\expo^{b}$. Once the trajectory first reaches a flat configuration, it no longer contributes, even if it subsequently leaves that configuration. We prepare a vertical height-one stripe in a height-zero background. Its width $w$ is fixed within an experiment and its first column is chosen uniformly. All comparisons between two layouts use the same initial distribution.

At fixed $L$, the first-barrier calculation in Sec.~\ref{sec:generator} gives the transient generator $Q_S$ for the stripe's position and width under layout $S$. Let $p_w$ assign weight $1/L$ to each starting position at width $w$. The predicted survival probability and loss density per unit $u$ are
\begin{align}
 S^{(0)}_{S,w}(u)&=p_w^{\mathsf T}\expo^{uQ_S}{\bf 1},
 &-\frac{\mathrm{d} S^{(0)}_{S,w}}{\mathrm{d}u}
 &=p_w^{\mathsf T}\expo^{uQ_S}\ell_S,\qquad
 \ell_S=-Q_S{\bf 1}. \label{supp:eq:survival}
\end{align}
The superscript denotes the $b\to\infty$ limit at fixed activated time. The loss vector has support at widths $2$ and $L-2$. For an initially wider stripe or gap, an interface must therefore move before collapse can occur. Interface motion determines which narrow stripes are reached and when. Two-column excursions determine how rapidly probability then leaves those states. Both rates follow from the attempt rates and the lattice geometry. No coefficient or time scale in Eq.~\eqref{supp:eq:survival} was fitted to the finite-temperature trajectories.

For a specified pair of layouts we compute $\Delta^{(0)}(u)=S^{(0)}_{1,w}(u)-S^{(0)}_{2,w}(u)$. With the real orthonormal eigenvectors $v_j$ of $Q_S$ and eigenvalues $-\lambda_j$, each layout contributes $\sum_j(p_w^{\mathsf T}v_j)(v_j^{\mathsf T}{\bf 1})\expo^{-\lambda_j u}$. The slowest mode fixes the asymptotic tail but its rate alone cannot locate an intermediate change of sign. We evaluated the full sum for each layout, scanned positive times for opposite signs, and refined the resulting root brackets numerically. The root at $u=0$ follows from identical initial survival and is excluded. The brackets each locate at least one sign-changing root.

For a width-three stripe we can determine the initial ordering directly from two elementary events. Write $m_x$ for the loss rate of a width-two stripe occupying columns $x,x+1$, and $\kappa_x$ for the rate of an interface shift across column $x$. A width-three stripe beginning at $x$ can lose its left column and subsequently collapse from $x+1,x+2$, or lose its right column and collapse from $x,x+1$. For $L\ge7$ the initial complement has width $L-3\ge4$. After one outward shift its width is still at least three, so that route cannot contribute a loss on the second event. The linear term in survival therefore vanishes, and expansion of Eq.~\eqref{supp:eq:survival} gives
\begin{equation}
 S^{(0)}_{S,3}(u)=1-B_Su^2+O(u^3),\qquad
 B_S=\frac{1}{2L}\sum_{x=0}^{L-1}
       \bigl(\kappa_x m_{x+1}+\kappa_{x+2}m_x\bigr).
 \label{eq:earlyloss}
\end{equation}
The column subscripts are cyclic; both rates in each product belong to the same layout. At $L=10$, $B_T=3.78716$ and $B_U=3.77016$. The placement of the exchanged rate changes the average of these products even though the overall attempt rate is fixed. At large $u$, positive overlap with the lowest mode gives $S^{(0)}_{S,3}(u)\sim a_S\expo^{-\lambda_Su}$ with $a_S>0$. Thus $B_T>B_U$ and $\lambda_T>\lambda_U$ put T below U in the initial and final limits. A single positive intermediate contrast then suffices for at least two intervening sign changes. Both inequalities hold also at $L=12$ ($B_T=4.33841$, $B_U=4.32270$, $\lambda_T=0.00137030$, $\lambda_U=0.00124958$).

\section{Layout counts and a size-dependent reversal criterion}
\label{sec:motif}
Let $s_x\in\{0,1\}$ mark the fast sites, $C_d=\sum_x s_xs_{x+d}$, and $H_3=\sum_xs_xs_{x+1}s_{x+2}$ on the cyclic row. Write the interface shift rate as $\kappa_x=k_0+k's_x$, and the loss rate of a two-column stripe as $m_x=m_{00}+m'(s_x+s_{x+1})+m''s_xs_{x+1}$, where $m'=m_{01}-m_{00}$ and $m''=m_{11}-2m_{01}+m_{00}$. At equal fast-site count, expanding Eq.~\eqref{eq:earlyloss} gives
\begin{equation}
 L\Delta B=(k_0m''+k'm')\Delta C_1+k'm'\Delta C_2+k'm''\Delta H_3 .
 \label{eq:counts}
\end{equation}
For a shift $d_0d_1\,10\,d_2d_3\to d_0d_1\,01\,d_2d_3$, the new minus old differences are $\Delta C_1=d_2-d_1$ and $\Delta C_2=d_1+d_3-d_0-d_2$. Thus $(\Delta C_1,\Delta C_2)=(1,0)$ identifies exactly the six-site exchange $001011\to000111$ (up to orientation); it has $\Delta H_3=1$. At $L=10$ the three coefficients of the count differences on the right of Eq.~\eqref{eq:counts} are $0.172673$, $0.172678$ and $-0.002734$. Every fourth-site placement therefore gives $\Delta B=0.016994$.

For a layout $s$ the comparison at an exponential time uses $G_s(a)=\int_0^\infty a \expo^{-au} S^{(0)}_{s,3}(u)\,{\rm d}u$. We solve the positive definite system $(aI-Q_s)h_s={\bf 1}$ and take $G_s=a p_3^\top h_s$. The test in the main text uses $a=0.2$ throughout. The signs of $\Delta B$ and $\Delta\lambda$ fix the sign of the survival difference near zero and in the far tail provided the differences are nonzero. When the early and late signs agree, a weighted average of the opposite sign establishes at least two distinct crossings. All differences and tolerances are included in the reproducibility data. For $L=10$ and fourth sites $j=6,7,8,9$, the $\Delta\lambda$ values are $0.001697$, $0.000542$, $0.001395$, and $0.000435$; $\Delta G$ is $0.02244$, $0.02985$, $0.03279$, and $0.01570$. Here A has fast sites $\{3,4,5,j\}$ and B has $\{2,4,5,j\}$. Only $j=9$ was represented by the original width-three T/U data.

The full ten-column scan comprised 210 labeled layouts and 560 unordered single-neighbor exchanges, or 28 exchange classes when a common rotation or reflection and reversal of the pair are identified. The original three-quantity test certifies five classes (100 of 560 labeled exchanges), including the four six-site classes. These counts are lower bounds on double crossing in the reduced dynamics. Reflection symmetry lets us count mirror-related exchanges together in the first-barrier model. The finite-temperature simulations include the oriented composite move and use the actual column sets listed below.

To pass from a fixed-$L$ certificate to sufficiently large finite $b$, choose finite times $0<u_1<u_2<u_3$ with strictly alternating differences in the edge model. Fixed-size activated convergence (Sec.~\ref{sec:generator}) preserves each sign for all sufficiently large $b$. At fixed size, the largest of the three thresholds applies to the pair. Taking the maximum over a finite family of pairs gives a common threshold.

For $L=11$ and $12$, the three inequalities hold at all five and six possible positions of the fourth site, respectively. Extending the size scan to $L=13,14,15,16$ gave $7/7$, $8/8$, $9/9$, and $10/10$. For $L=15$, $j=9$, the A-minus-B survival differences at $u=0.1786,\,2.7095,\,74.7633,\,350.1651,\,870.2136$ are approximately $-0.0393$, $+3.7539$, $-0.1220$, $+0.0366$, and $-0.2360$ percentage points. They bracket four sign changes of the limiting curves. At $L=9$ only one of three positions satisfies the inequalities for the exponential-time comparison; the model gives two opposite sign changes also for the other two upon direct propagation. At $L=8$ the exponential-time test succeeds at one position. The other position permits an all-time comparison, as follows.

Take $L=8$, $j=7$, and write $P_s=I+Q_s/16$. These matrices are nonnegative and substochastic. For $D_n=p_3^\top(P_B^n-P_A^n){\bf 1}$, uniformization gives
\begin{equation}
 S^{(0)}_{B,3}(u)-S^{(0)}_{A,3}(u)= \expo^{-16u}\sum_{n\ge0}\frac{(16u)^n}{n!}D_n .
\end{equation}
The $n=0,1$ terms vanish. We bounded the two hopping rates and three two-column loss rates by enclosing the residuals of their finite Dirichlet problems, rounded the bounds outward to a $10^{-8}$ grid, and propagated lower and upper transition matrices using integers. For $2\le n\le600$ the smallest lower bound on $D_n$ was $0.00014378$. At $n=600$ the lower bound exceeded $0.2179$. For the coordinatewise lower vector for B and upper vector for A at step 600, the minimum next-step ratio for B exceeded $0.99862$, while the maximum ratio for A was below $0.99061$. Positivity bounds the two subsequent vectors by their step-600 vectors scaled by the corresponding powers of these ratios, from below for B and from above for A. Averaging over the width-three starts preserves the strict ordering because the step-600 average for B is already larger and its ratio is larger. Hence B has strictly larger survival for every $u>0$. At the same rates and stripe width, this placement on the shorter ring retains a fixed ordering in the edge model.

\section{Full-lattice survival on the ten-column torus}
\label{sec:full}
In both experiments the lattice is $10\times10$, $q=4$, and $b=14$. On row $y=0$ a fast site attempts each signed single-site move at rate $0.1001$ and a slow site at $0.0001$. The other rows and all composite moves have unit attempt rate for each sign. A pair of layouts differs by moving one fast site. The bath and the sum of all attempt rates are held fixed. Full-lattice estimates use the continuous-time Metropolis process with all of these moves and their exact energy changes.

For the width-three stripe, layouts T and U have fast columns $\{0,4,8,9\}$ and $\{0,4,7,9\}$, respectively. Equation~\eqref{supp:eq:survival} has sign-changing roots near $1.588$ and $26.62$. The three observation times in Table~\ref{tab:endpoints} were fixed from the model before generating the full-lattice sample. For the width-four comparison, we screened arrangements of four fast sites among ten columns with the interface generator. The pair $A_4$, $\{0,1,3,6\}$, and $B_4$, $\{0,1,4,6\}$, was chosen for the signs it predicted at $u=2$ and $460$. Its model root is near $17.52$. The new lattice trajectories test this selected pair.

\begin{table}[htbp]
\centering
\caption{Ten-column tests of first-flat survival. Each contrast is the first named layout minus the second, in percentage points. The two middle survival columns are probabilities from the full lattice. Each interval is simultaneous over the listed times for its layout pair.}
\label{tab:endpoints}
{\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lrrrrr}
\hline
Pair and width & $u$ & Model contrast & First survival & Second survival & Lattice contrast [95\% interval]\\
\hline
T/U, $w=3$ & 0.784 & $-1.17$ & 0.70877 & 0.72160 & $-1.283\;[-1.842,-0.725]$\\
           & 4.925 & $+3.75$ & 0.38277 & 0.34462 & $+3.815\;[+3.477,+4.153]$\\
           & 460   & $-1.98$ & 0.07360 & 0.09385 & $-2.025\;[-2.363,-1.687]$\\
$A_4/B_4$, $w=4$ & 2     & $-4.88$ & 0.84969 & 0.89744 & $-4.775\;[-5.246,-4.304]$\\
           & 460   & $+2.66$ & 0.23469 & 0.21166 & $+2.303\;[+1.613,+2.994]$\\
\hline
\end{tabular}}
\end{table}

\begin{table}[htbp]
\centering
\caption{Counts of trajectories surviving from each starting column $x$ on the ten-column torus. The denominator in each T or U entry is $6\,000$ and in each $A_4$ or $B_4$ entry is $3\,200$. Within each layout the later survivors are a subset of the earlier ones.}
\label{tab:counts}
\begin{tabular}{r rrr rrr rr rr}
\hline
&\multicolumn{3}{c}{T}&\multicolumn{3}{c}{U}&\multicolumn{2}{c}{$A_4$}&\multicolumn{2}{c}{$B_4$}\\
$x$ & 0.784 & 4.925 & 460 & 0.784 & 4.925 & 460 & 2 & 460 & 2 & 460\\
\hline
0&$3\,970$&$1\,572$&23&$3\,872$&938&10&$1\,207$&5&$2\,326$&12\\
1&$5\,984$&$5\,944$&$1\,656$&$5\,990$&$5\,951$&$2\,204$&$3\,194$&$1\,094$&$2\,030$&9\\
2&$3\,390$&110&6&$3\,440$&148&9&$3\,194$&$1\,150$&$3\,200$&$1\,034$\\
3&$5\,989$&$5\,875$&$1\,040$&$5\,983$&$5\,894$&$1\,415$&$1\,604$&11&$3\,187$&900\\
4&$3\,454$&133&3&$3\,984$&574&4&$3\,195$&894&$3\,188$&926\\
5&$5\,992$&$5\,948$&$1\,664$&$3\,982$&556&11&$3\,198$&$1\,081$&$3\,193$&931\\
6&$3\,887$&$1\,471$&11&$5\,990$&$5\,937$&$1\,966$&$3\,192$&$1\,151$&$3\,189$&$1\,078$\\
7&$3\,942$&966&7&$2\,696$&185&2&$3\,191$&$1\,149$&$3\,195$&$1\,057$\\
8&$1\,974$&9&0&$3\,933$&360&5&$2\,023$&8&$2\,031$&13\\
9&$3\,944$&938&6&$3\,426$&134&5&$3\,192$&967&$3\,179$&813\\
\hline
\end{tabular}
\end{table}

At each time let $k_{Sx}$ of $m$ trajectories at starting column $x$ survive, and let $\widehat p_{Sx}=k_{Sx}/m$. The equal-weight estimate and its variance estimate are
\begin{equation}
 \widehat S_S=\frac{1}{L}\sum_x\widehat p_{Sx},\qquad
 \widehat V_S=\frac{1}{L^2}\sum_x
       \frac{\widehat p_{Sx}(1-\widehat p_{Sx})}{m-1}.
 \label{eq:stratified}
\end{equation}
The layouts have independent trajectories. For $K$ fixed times in one comparison, the two-sided normal intervals for the differences have half-width
$\Phi^{-1}(1-0.05/(2K))\sqrt{\widehat V_1+\widehat V_2}$, where $\Phi$ is the standard normal distribution function. Bonferroni adjustment accounts for all times in the comparison and permits dependence between times on the same path. Table~\ref{tab:counts} gives the input for all five estimates. The two ten-column runs used master seeds $2071212243$ (T,U) and $2071212244$ ($A_4,B_4$); within each run trajectory seeds were drawn without replacement and allocated to the two layouts.

The signed survival difference in the full dynamics is continuous: the total proposal rate of the finite lattice is bounded, which also bounds the probability that the first flat hit occurs in a short interval. For T and U the simultaneous signs therefore locate at least one reversal in each of $(0.784,4.925)$ and $(4.925,460)$. For $A_4$ and $B_4$ they locate at least one in $(2,460)$. These intervals bracket crossings at finite temperature. The more precise times obtained from Eq.~\eqref{supp:eq:survival} refer to the limiting generator.

\section{A square-size comparison at fixed stripe width}
\label{sec:larger}
The square-size test extends the original rate pattern with $d=(L-2)/2$ and fast columns $\{0,d,2d,2d+1\}$ (T) or $\{0,d,2d-1,2d+1\}$ (U). At $L=12$ these are $\{0,5,10,11\}$ and $\{0,5,9,11\}$. The width remains three, $q=4$, $b=14$, and all site rates are as in Sec.~\ref{sec:full}. Per layout the transient generator has $L(L-3)=108$ states. A logarithmic scan over $10^{-4}\le u\le30000$ with 1201 grid points and numerical refinement gave roots $0.38454$ and $26.89858$. For the times $0.2$, $3.25$, and $900$, it predicted contrasts of $-0.05445$, $+4.72546$, and $-1.02671$ percentage points, respectively. The small early contrast motivated separate samples: the specified short-time sample is $500\,000$ trajectories per layout per starting position, compared with $2\,000$ per position for the two later measurements. The three times and the two sample sizes were fixed before collecting these finite-temperature trajectories.

The two samples used disjoint trajectory seeds and stopped at first passage or their respective final observation time. For 240 further seeds per layout, the stopped simulator and the full event simulator gave the same indications of survival at the stopping time and identical finite hitting times through $u=3.25$ (115 finite times for T and 133 for U). We estimated the three contrasts using Eq.~\eqref{eq:stratified} with $L=12$ and a common Bonferroni multiplier $2.39398$. Tables~\ref{tab:largerend} and \ref{tab:largercounts} give the contrasts and survivor counts.

\begin{table}[htbp]
\centering
\caption{Survival comparisons for a width-three stripe on the $12\times12$ lattice, at times fixed before simulation. Model and full-lattice contrasts are T minus U in percentage points. The intervals are simultaneous over all three observations.}
\label{tab:largerend}
{\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}
\hline
$u$ & Paths per layout & $S_T$ (lattice) & $S_U$ (lattice) & Model contrast & Lattice contrast [95\% interval]\\
\hline
0.2  & $6\,000\,000$ & 0.931290 & 0.932578 & $-0.05445$ & $-0.12885\;[-0.16256,-0.09514]$\\
3.25 & $24\,000$   & 0.512958 & 0.466542 & $+4.72546$ & $+4.64167\;[+4.07829,+5.20504]$\\
900  & $24\,000$   & 0.076208 & 0.083875 & $-1.02671$ & $-0.76667\;[-1.32018,-0.21316]$\\
\hline
\end{tabular}}
\end{table}

The finite-temperature signs bracket at least one reversal in $(0.2,3.25)$ and another in $(3.25,900)$. The limiting curve predicts the signs of all three contrasts. At $u=0.2$ it underestimates the magnitude of the observed difference: the lattice contrast minus the prediction is $-0.07440$ percentage points, with interval $[-0.10811,-0.04069]$. At the subsequent two times the limiting predictions fall within the respective sampling intervals. The larger square therefore tests the sign change on a new geometry and also resolves a finite-temperature discrepancy at the earliest observation.

\begin{table}[htbp]
\centering
\caption{Counts of survivors on the $12\times12$ lattice by initial column. The early sample has $500\,000$ trajectories per column per layout. The later two counts use a second sample of $2\,000$ per column per layout.}
\label{tab:largercounts}
\begin{tabular}{r rrr rrr}
\hline
 & \multicolumn{3}{c}{T} & \multicolumn{3}{c}{U}\\
$x$ & $u=0.2$ & 3.25 & 900 & $u=0.2$ & 3.25 & 900\\
\hline
0 & $451\,211$ & 607 & 4 & $450\,569$ & 465 & 5\\
1 & $499\,728$ & $1\,978$ & 424 & $499\,690$ & $1\,987$ & 441\\
2 & $499\,694$ & $1\,977$ & 362 & $499\,728$ & $1\,980$ & 437\\
3 & $447\,607$ & 116 & 0 & $447\,344$ & 116 & 3\\
4 & $499\,658$ & $1\,969$ & 190 & $499\,663$ & $1\,956$ & 244\\
5 & $447\,642$ & 133 & 3 & $447\,492$ & 121 & 1\\
6 & $499\,691$ & $1\,964$ & 402 & $499\,742$ & $1\,986$ & 453\\
7 & $499\,726$ & $1\,978$ & 437 & $447\,650$ & 110 & 2\\
8 & $451\,240$ & 634 & 6 & $499\,706$ & $1\,983$ & 423\\
9 & $449\,102$ & 476 & 1 & $407\,185$ & 139 & 0\\
10 & $393\,270$ & 7 & 0 & $450\,629$ & 252 & 4\\
11 & $449\,169$ & 472 & 0 & $446\,071$ & 102 & 0\\
\hline
\end{tabular}
\end{table}

\section{Independent tests of the layout rule in the full lattice}
\label{sec:prospective}
All six comparisons in Table~\ref{tab:layouttests} use a $10\times10$ square, $w=3$, and $b=14$. Time points, sign predictions and sample allocations were fixed for these six pairs before generating any of the new trajectories. The three new realizations represent the remaining fourth-site positions. For the placement adjacent to the fast triple, the lattice uses the reflected pair $\{0,1,2,3\}/\{0,1,2,4\}$, obtained from the $j=6$ pair by $x\mapsto6-x$. The nonadjacent pair was selected by the three-quantity criterion. The pair with equal quadratic losses was selected because propagation predicts a double crossing. The final comparison tests a predicted change of sign between two times.

Each layout and time has its own independent sample, split equally among the ten stripe translations. For 800 paths with identical seeds, the two simulation implementations agree on the first-flat times and on which paths survive to the stopping time. In all, the six pairs use 47\,522\,000 new trajectories. For each difference we sum the two variance estimates based on the starting columns in Eq.~\eqref{eq:stratified}. Two-sided normal intervals use $z=\Phi^{-1}(1-0.05/34)=2.97382$ throughout. The full data give counts by starting column for each layout and time, seed assignments, the model predictions fixed before simulation and the simulation code.

\begin{table}[htbp]\centering
\caption{New $10\times10$ full-lattice tests. Sets list the actual fast columns in the order A/B; differences are A minus B in percentage points. $N$ is trajectories per layout at that time. The 95\% intervals are simultaneous over all 17 rows.}\label{tab:layouttests}
{\small\setlength{\tabcolsep}{4pt}\begin{tabular}{llrrrrl}
\hline
Comparison & Fast columns A/B & $u$ & $N$ & Model & Full lattice & Simultaneous interval\\\hline
Six-site $j=7$ & 0124/1249 & 0.29208 & $4\,481\,000$ & $-0.098$ & $-0.202$ & $[-0.260,-0.144]$\\
 &  & 5 & $20\,000$ & $+5.205$ & $+4.845$ & $[+4.209,+5.481]$\\
 &  & 822.1 & $20\,000$ & $-2.522$ & $-2.410$ & $[-3.030,-1.790]$\\
Six-site $j=8$ & 0125/1259 & 0.25749 & $6\,580\,000$ & $-0.078$ & $-0.168$ & $[-0.214,-0.122]$\\
 &  & 5.3066 & $20\,000$ & $+5.339$ & $+5.605$ & $[+4.823,+6.387]$\\
 &  & 563.2 & $20\,000$ & $-3.637$ & $-3.500$ & $[-4.092,-2.908]$\\
Six-site $j=6$ & 0123/0124 & 0.0233647 & $10\,000\,000$ & $-0.00043$ & $-0.02375$ & $[-0.02842,-0.01908]$\\
 &  & 7.8996 & $20\,000$ & $+3.249$ & $+3.000$ & $[+2.300,+3.700]$\\
 &  & 448.63 & $20\,000$ & $-6.086$ & $-5.770$ & $[-6.505,-5.035]$\\
Nonadjacent & 0126/0236 & 0.70595 & $76\,000$ & $-1.018$ & $-1.359$ & $[-1.968,-0.751]$\\
 &  & 5.3066 & $20\,000$ & $+2.325$ & $+1.845$ & $[+1.132,+2.558]$\\
 &  & 724.72 & $22\,000$ & $-0.908$ & $-0.677$ & $[-1.198,-0.157]$\\
Equal initial loss & 0136/0137 & 1.0305 & $2\,366\,000$ & $+0.188$ & $+0.151$ & $[+0.038,+0.264]$\\
 &  & 7.746 & $20\,000$ & $-1.260$ & $-1.455$ & $[-1.945,-0.965]$\\
 &  & 724.72 & $36\,000$ & $+0.757$ & $+0.861$ & $[+0.429,+1.294]$\\
Two-time control & 0246/0247 & 1.0305 & $20\,000$ & $-1.751$ & $-1.850$ & $[-2.867,-0.833]$\\
 &  & 11.307 & $20\,000$ & $+9.723$ & $+9.780$ & $[+9.418,+10.142]$\\
\hline\end{tabular}}
\end{table}

\subsection{Changing the square side with the six-site move fixed}
At $L=11$ we chose $j=8$, and at $L=8$ we tested $j=7$, with layouts A $=\{3,4,5,j\}$ and B $=\{2,4,5,j\}$ at both sizes. Width, bath and microscopic rates are as in the preceding six comparisons. We fixed times, allocations and signs for the cross-size experiment before drawing its independent sample of 8\,200\,028 trajectories. Starts were balanced over the $L$ translations. Intervals use Eq.~\eqref{eq:stratified} and $z=\Phi^{-1}(1-0.05/12)=2.63826$ for the six contrasts together. At $L=11$ only the earliest limiting prediction falls outside its measured interval. All three eight-column observations agree with the limiting prediction within their sampling intervals. Table~\ref{tab:crosssizes} gives the estimates.
\begin{table}[htbp]
\centering
\caption{Finite-temperature test on two new layouts. The model and lattice columns give A-minus-B survival in percentage points. The 95\% intervals cover the six contrasts fixed before simulation.}\label{tab:crosssizes}
{\small\begin{tabular}{rrrrrr}\hline
$L$ & $u$ & Paths per layout & Model & Lattice & 95\% interval\\ \hline
11 & 0.23536 & $3\,999\,996$ & $-0.067$ & $-0.177$ & $[-0.227,-0.127]$\\
11 & 4.8468 & $20\,009$ & $+4.928$ & $+5.013$ & $[+4.334,+5.692]$\\
11 & 989.78 & $20\,009$ & $-2.024$ & $-2.059$ & $[-2.525,-1.593]$\\
8 & 1 & $20\,000$ & $-2.790$ & $-2.885$ & $[-4.004,-1.766]$\\
8 & 5 & $20\,000$ & $-7.870$ & $-8.060$ & $[-8.913,-7.207]$\\
8 & 15 & $20\,000$ & $-20.386$ & $-20.280$ & $[-20.682,-19.878]$\\
\hline\end{tabular}}
\end{table}

\section{Construction of the interface generator}\label{sec:generator}
Write $F_i=4h_i-\sum_{j\sim i}h_j$. An ordinary move at $i$ has cost $2\pm F_i$, and a composite move at $i,j=i+\hat x$ has cost $2q^2+q+2\pm(qF_i-F_j)$. In a binary height configuration, $|F_i|\le4$. A composite move then costs at least $2q^2-3q-2\ge7$, and an ordinary move that leaves the binary range costs at least two. Starting from a straight binary stripe, the cost-one entrance and the subsequent motion at the barrier up to the first downhill exit therefore use ordinary flips within the binary heights.

A vertical stripe is specified by its first column $x$ and its width $w\in[2,L-2]$. Its energy is $L$. The four boundary-adjacent columns provide all $4L$ single-site entrances with cost one. When moving a boundary leaves both the stripe and its complement at least two columns wide, the active column carries an arc of flipped sites. At the barrier, flipped sites can be added or removed at the ends of this arc. The empty and full arcs end the excursion. Let $p_y$ be the probability of filling a column started with a single flipped site at row $y$ before the arc disappears, and let $\rho_y=\gamma_x$ at $y=0$ and $1$ otherwise. The column shift rate on the activated time axis is $\kappa_x=\sum_y \rho_y p_y$. The probabilities solve a finite Dirichlet problem with values zero and one at the empty and full arcs. The weighted edge rates implement the corresponding local proposals.

When a stripe two columns wide shrinks, both columns can change during the excursion. The same applies to a complement two columns wide, by interchanging heights zero and one. Outside the two active columns each site has at most one occupied neighbor, so adding a site there is uphill. Each state records the binary occupations of the sites in both columns. The excursion follows zero-cost flips at energy $L+1$ and stops at a downhill exit. A downhill return to the full two columns gives a failed attempt. Every other downhill exit is a proper subset of the two columns. Within the occupied set, a site with at most two occupied neighbors can be deleted without an energy increase. If a nonempty subset contained only sites with three occupied neighbors, each occupied site would require both its vertical neighbors and its partner in the other column to be occupied. Iterating this requirement fills both columns. Thus every nonempty proper subset admits a nonincreasing deletion path to empty columns. Positive rates and finiteness imply absorption at the flat state under the zero-temperature motion after this nonreturn exit. Applying this argument to the holes gives the analogous loss at the upper end of the width range.

The generator $Q_S$ is the sum of the successful column shifts and the losses at the two narrow ends. Its row sum is minus the loss rate. Reversibility and the common stripe energy make its transient part symmetric. A direct comparison with the full first-barrier graph gives the discrepancies for the vertical block in Table~\ref{tab:generator-check}.
\begin{table}[htbp]
\centering
\caption{Agreement between the full first-barrier graph and the reduced vertical-stripe generator. Discrepancies are maximum absolute differences between corresponding generator entries.}
\label{tab:generator-check}
\begin{tabular}{rcrr}
\hline
$L$ & Layout & Saddle states & Maximum discrepancy\\
\hline
8 & T and U & $126\,208$ each & $1.1\times10^{-14}$\\
10 & T and U & $770\,800$ each & $4.1\times10^{-14}$\\
\hline
\end{tabular}
\end{table}
In these computations the first-barrier graph gives zero entries between the vertical and horizontal stripe blocks.

For the square sizes considered here ($L\geq8$), the nonreturn exits of a two-column excursion have energy at most $L$. A site outside the two columns has at most one occupied neighbor, so no zero-temperature move adds a site there. Leaving the binary range and making a composite move also cost positive energy. A return to the full two columns would require a configuration with just one hole, which has energy $L+1$. It is therefore inaccessible from a nonreturn exit using nonincreasing moves. The deletion construction above gives a path to the flat state of at most $2L$ steps from any such exit. If $R$ is the total signed proposal rate and $\rho_{\min}>0$ the least ordinary attempt rate, then within $2L$ proposals the zero-temperature process follows a deletion path with probability at least $(\rho_{\min}/R)^{2L}$. Thus the additional physical time from a nonreturn exit to flattening has uniformly bounded mean at this fixed $L$, including the complementary case.

In the trace clock, which counts only time spent on straight stripes, the number of first-barrier attempts up to activated time $U$ has uniformly bounded expectation. Arc and two-column excursions also have bounded mean duration at fixed size: their finite zero-temperature graphs have an exit in every reachable component. Including the final relaxation just bounded gives an expected time omitted by the trace clock of order $1$ in physical units, or $O(\expo^{-b})$ in activated units. A common-proposal coupling bounds the chance of an unaccounted uphill acceptance by $O(\expo^{-b})$: the omitted excursions and final relaxation have bounded total mean duration, and on a straight stripe higher entrances cost at least two. Thinning the cost-one attempts by their zero-temperature exit probabilities gives the generator $Q_S$. Its absorption time has a continuous distribution at positive times. The time-change and coupling bounds give pointwise convergence of $S_S(u\expo^{b}|w)$ to the edge survival at each fixed $u>0$, for the positive-rate patterns and initial widths $2\leq w\leq L-2$ on the fixed square sizes considered here. Once flat, leaving costs at least two, so escape from flat also vanishes on this time scale.

\section{Terminal waiting at finite temperature}
In the limiting edge dynamics, an exit through a two-column stripe or a two-column gap enters the flat state immediately. At finite $b$ a configuration reaching such an exit can retain slow sites on the patterned row. We count the slow sites in the two columns of the exit as the number of potentially uncleared sites. This assigns $k=0,1,2$ to each absorbing channel in the edge generator. The count depends on the column rates and does not resolve the exit configuration. Some of the counted sites may have cleared before the exit.

For each layout, split the loss vector $-Q{\bf 1}$ into vectors $r_k$ with support on exits of type $k$. A state of the reduced chain has horizontal start $x$ and width $w$. At $w=2$ the columns used in the count are $x,x+1$; at $w=L-2$ they are $x-2,x-1$, with periodic indexing. At inverse temperature $b$ we give each remaining site an independent exponential clock with rate $c=\eta\expo^b$ in activated time. The clock represents the wait for a favorable update. We neglect the waiting at fast sites and the coupling between the remaining updates. Loss occurs when the last clock has finished. This gives the survival estimate
\begin{equation}
 S_{\mathrm{wait}}(u)=p_w^{\mathsf T}\expo^{uQ}{\bf 1}
 +\sum_{k=1}^{2}\int_0^u p_w^{\mathsf T}\expo^{vQ}r_k
 \big[1-(1-\expo^{-c(u-v)})^k\big]\,\mathrm{d}v .
\end{equation}
Numerically we attach two transient states for two and one potentially uncleared sites to the original generator. Transitions in this chain have rates $2c$ and $c$ toward zero and allow no return to the stripe states. The waiting term increases each layout's survival probability and can shift their difference in either direction. At every fixed positive $u$ it tends to zero as $b\to\infty$ at fixed $L$. The approximation neglects regrowth, fluctuations in the number of uncleared sites at the exit, and other finite-temperature excursions.

The combined analysis at $b=14$ brings together the 31 sampled time-point contrasts in Tables~\ref{tab:endpoints}, \ref{tab:largerend}, \ref{tab:layouttests}, and \ref{tab:crosssizes}. We use the standard errors computed from the within-position variances and apply the two-sided Bonferroni multiplier over 31 contrasts. The observations include repeated layouts and time points on shared paths. The two width-four T/U contrasts in Sec.~\ref{sec:phase-readouts} come from a separate sample and are outside this family. We chose one pair after inspecting these discrepancies and fixed the two additional temperature predictions, observation time, sample sizes and seed blocks before simulating them. At each temperature and layout, the five million paths were split evenly among the ten translations. We used the same full-lattice algorithm and separate random streams for the four samples. The count data, before-simulation prediction record, and calculations are included in the reproducibility archive.

\section{Rate contrast for the six-site exchange}
At $L=10$ and $w=3$ we evaluated $\Delta B$, $\Delta\lambda$, and $\Delta G(0.2)$ for the fourth fast column at $j=6,7,8,9$, fixing $\gamma=0.1$. We used $\eta=10^{-4},2\times10^{-4},5\times10^{-4},10^{-3},2\times10^{-3},5\times10^{-3},10^{-2}$. All three differences are positive in all 28 combinations of fourth-site position and slow-site rate. At $\eta=10^{-2}$ their minima over the four positions are $0.01433488$, $0.00639350$, and $0.0003768015$, respectively. The attempt-rate ratio $(\eta+\gamma)/\eta$ is 11 at this slow-site rate.

\section{Modular-phase comparison with stripe survival}\label{sec:phase-comparison}
Define $M=(q^L-1)/(q-1)$ and the residue
\begin{equation}
 \begin{aligned}
 I(h)&=\sum_{x=0}^{L-1}q^x h_{x,0}\pmod M,\\
 W_m(h)&=\exp(2\pi\ii mI(h)/M).
 \end{aligned}
 \label{eq:charge}
\end{equation}
A common height shift adds a multiple of $M$. Composite updates leave $I$ invariant, including across the periodic boundary, since $q^L-1=(q-1)M$. A single update at position $x$ on the row rotates $W_m$ by $\pm 2\pi m q^x/M$. The measured correlation is
\begin{equation}
 C_m(t)=
 \frac{\operatorname{Re}\mathbb E_{\rm str}[\overline{f_b(h_0)}f_b(h_t)]}
 {\mathbb E_{\rm str}|f_b(h_0)|^2},\qquad
 f_b=W_m-\langle W_m\rangle_b ,
 \label{eq:corr}
\end{equation}
where the expectation starts from that stripe ensemble and the subtracted mean uses the Gibbs law. Both rate patterns therefore start at $C_m(0)=1$.

Figure~\ref{fig:cross} compares the high-temperature and $b=14$ phase decays. Section~\ref{sec:hot-phase} gives the exact high-temperature rates. Section~\ref{sec:phase-modes} links the low-temperature reversal to the stripe modes, and Sec.~\ref{sec:phase-measurements} gives the finite-temperature data. Section~\ref{sec:phase-readouts} compares observables on the same trajectories. Sections~\ref{sec:phase-contrast} and \ref{sec:phase-periodic} give the lower-contrast and periodic cases.

\section{The rate exchange at high temperature}\label{sec:hot-phase}
In the $b=0$ limit an ordinary move on the patterned row at $x$ changes the phase by $\pm 2\pi m q^x/M$. Each sign has rate $\gamma_x$, so the negative of the Fourier eigenvalue gives the decay rate
\begin{equation}
   r(m)=4\sum_x\gamma_x\sin^2(\pi m q^x/M).
   \label{eq:hot}
\end{equation}
Since the residue's stationary law is uniform, the prepared correlation is the corresponding exponential for any initial ensemble. This is also the $b\downarrow0$ Gibbs-centered limit at fixed $L$ and fixed observation time. Pinning one height off the patterned row turns each residue class into a coset of the same finite-index lattice. The scaled Gaussian sums over the cosets have the same leading integral as $b\downarrow0$, so the Gibbs mean of every nontrivial phase tends to zero. Starting from a fixed stripe, the bounded proposal rate on a fixed time interval gives convergence of the dynamics by coupling the acceptance draws. The composite and off-row moves preserve the residue. For $L=2d+2$ and $d\ge3$, use the fast columns $T=\{0,d,2d,2d+1\}$ and $U=\{0,d,2d-1,2d+1\}$. Set $z=q^d$, $A=q^2z^2-1$, and $m=q^2(q^d-1)/(q-1)$. The fractions $mq^{2d}/M$ and $mq^{2d-1}/M$ differ by integers from $(z-1)/A$ and $-(qz^2-z/q)/A$, respectively. The respective magnitudes of the phase jumps in cycles (one cycle equals $2\pi$ radians) are $\theta_T=(z-1)/A$ and $\theta_U=(qz^2-z/q)/A$. To compare them, use
\begin{align}
 qA(\theta_U-\theta_T)&=q^2z^2-(q+1)z+q,\\
 qA(1-2\theta_U)&=q^2(q-2)z^2+2z-q .
\end{align}
Both right-hand sides are positive for $q\ge3$ and $z\ge1$. Their expansions in $q-3,z-1$ have nonnegative coefficients and positive constant terms. Since both angles in cycles lie strictly between zero and one half, the phase correlation decays more slowly with a fast site at $2d$ than at $2d-1$. The fixed rate floor cancels from the comparison.

The ordering of the two jump magnitudes gives $r_T(m)<r_U(m)$. With $\eta=10^{-4}$, $\gamma=0.1$, $q=4$, and $L=10$, Eq.~\eqref{eq:hot} gives $0.000555$ and $0.200478$. At $b=0.15$ the simulated logarithmic decay rates over $4\le t\le12$ are $0.000295$ and $0.11075$, in the same order [Fig.~\ref{fig:cross}(a)].

\begin{figure}[t]
 \centering
 \includegraphics[width=.96\textwidth]{crossing.pdf}
 \caption{Relaxation of the same prepared phase on a $10\times10$ torus with $q=4$, $w=4$, and $m=1360$. Blue circles denote T with fast sites at $\{0,4,8,9\}$ and orange squares U with fast sites at $\{0,4,7,9\}$. T has two longest gaps and U has one. (a) Both layouts have the same total attempt rate. The slower decay for T persists at $b=0.15$. (b) At $b=14$ the correlations cross at fixed bath temperature. Solid lines join full-dynamics observations, with pointwise $95\%$ error bars. Dashed curves in (b) are obtained from the two-interface generator without fitting to these observations. The inset resolves the initial decay over $0\le u\le8$. The two panels use physical time $t$ and activated time $u=t\expo^{-b}$, respectively. OpenAI GPT-6.2 Sol assisted with the plotting script.}
 \label{fig:cross}
\end{figure}

\section{Slow-mode weight and the interface rate difference}\label{sec:phase-modes}
For the limiting process let $f=W_m-1$ on straight stripes, and let $p_i$ be the initial probability of stripe $i$. The absorption value of $f$ is zero. The correlation is
\begin{equation}
 C^{(0)}_{m,S}(u)=\frac{\operatorname{Re}\sum_i p_i\bar f_i(\expo^{uQ_S}f)_i}
 {\sum_i p_i|f_i|^2}.
\end{equation}
For positive column rates the stripe graph is connected. The lowest eigenvalue $\lambda_S$ of $-Q_S$ is simple and has a unit positive eigenvector $v_S$. Its uniqueness makes $v_S$ even under the swap $(x,w)\mapsto(x+w,L-w)$. Under this swap, $W_m$ is conjugated, so $v_S^{\mathsf T}f$ is real. The leading coefficient is
\begin{equation}
 a_S = \frac{(\sum_i p_i v_{S,i}\operatorname{Re} f_i)
                (\sum_j v_{S,j}\operatorname{Re} f_j)}
               {\sum_i p_i|f_i|^2} > 0
\end{equation}
whenever $W_m\ne1$ on a stripe of positive initial probability. Each numerator factor is strictly negative. For the family in Sec.~\ref{sec:hot-phase}, consider the initial stripe starting at $x=0$ with $w=d$. Its phase in cycles before reducing the residue equals
\begin{equation}
 \frac{mI}{M}=\frac{q^2(z-1)^2}{(q-1)(q^2z^2-1)}\in (0,1/(q-1)).
\end{equation}
Thus it has a nontrivial phase for all $q\ge3$, and the uniform-position preparation includes it. The low-temperature eigenvalue comparison is independent of $q$ because the first-barrier generator contains only ordinary flips. At $L=10$ for $w=4,m=1360$ the two weights are $0.435$ and $0.486$. The eigenvectors were evaluated in the even symmetry sector to resolve nearly degenerate pairs.

For the width-four preparation at $L=10$ and $q=4$, all outgoing stripe moves at the first barrier are column shifts. At $u=0$ the initial phase response per unit shift rate in column $x$ is
\begin{equation}
 A_x =
 \frac{\sum_{i\in\mathcal I}\sum_{j:\, i\to_x j}
        \operatorname{Re}\{\bar f_i(f_j-f_i)\}}
      {\sum_{i\in\mathcal I}|f_i|^2},
\end{equation}
where $\mathcal I$ is the set of ten starting positions and $i\to_xj$ denotes an interface move across column $x$. For $m=1360$, $A_7=-0.287906$ and $A_8=2.84289\times10^{-5}$. Exchanging the attempt rates gives $(C^{(0)}_{m,T})'(0)-(C^{(0)}_{m,U})'(0)=(\kappa_{\rm fast}-\kappa_{\rm slow})(A_8-A_7)=0.259741$.

Let $c^S_{ij}$ be the symmetric off-diagonal jump rates and $\ell^S_i$ the losses. Taking the inner product of the eigen-equations with the positive eigenvector of the other layout, and subtracting, yields
\begin{align}
(\lambda_T-\lambda_U)\langle v_T,v_U\rangle
 &=\sum_{i<j}(c^T_{ij}-c^U_{ij})(v_{T,i}-v_{T,j})(v_{U,i}-v_{U,j})\nonumber\\
 &\quad+\sum_i(\ell^T_i-\ell^U_i)v_{T,i}v_{U,i}.
\end{align}
The two contributions per unit overlap at $L=10$ are $+4.35018\times10^{-4}$ and $-3.13\times10^{-9}$. Separating the hopping sum by the column that changes on each edge leaves column 7 at $-0.000663694$ and column 8 at $+0.001098712$. The other columns have identical hopping rates. Combining the T hopping with the U losses gives $\lambda=0.00268193$, and combining U hopping with T losses gives $\lambda=0.00224690$. The pure-layout eigenvalue ratios $\lambda_T/\lambda_U$ at $L=8,10,12,14,16$ are $1.33254,1.19361,1.09661,1.06389,1.04568$. The inequality at each size can be checked by bounding the eigenvalue of $H=-Q_S$ between the minimum and maximum of $(Hv)_i/v_i$ for a positive trial vector $v$.

In the low-temperature limit at fixed $L$ and $u$, the Gibbs-centered phase tends to $W_m-1$. The generator is symmetric by reversibility and the equal energy of straight stripes. For $L=10$, the decay rates of T and U are $0.00268192$ and $0.00224690$. A shift by one column requires the flipped sites to wrap around the torus and reach the patterned row. The shift rate for a slow column is $0.00180$, compared with $0.904$ for a fast column. Moving the fast site from column 7 to 8 leaves the sum of column shift rates fixed and changes where the slow stripe mode encounters the faster step.

For $w=4$ and $m=1360$, an interface move across column 8 contributes almost nothing to the initial phase decay. A shift across column 7 reduces the correlation. The limiting initial slopes are $-0.000963$ (T) and $-0.26070$ (U). T initially retains more phase correlation, and its larger $\lambda_T$ gives it a faster late decay. The predicted crossing is at $u=111.45$.

\section{Phase-correlation measurements and their uncertainty}\label{sec:phase-measurements}
Continuous-time events used the full energy differences for both signed moves at each plaquette. Direct Gillespie sampling with a tree of rates provided the holding times and event choices. OpenAI GPT-6.2 Sol assisted with the Python code for the rate calculations and trajectories. A separate SymPy calculation checks the phase-jump identities and exact high-temperature rates. For each rate layout the starting position was uniform and the same number of independent trajectories was generated for every position. The centered phase covariance was averaged over positions after forming the products on each path. At $b=0.15$ the Gibbs mean of the phase was estimated using two independent sets of single-site Gibbs chains, initialized separately and run for $384$ and $768$ preliminary sweeps, respectively, before sampling. With a mean of $-0.0042944$, shifting that mean by $\pm0.03282$ leaves the rate ordering at $b=0.15$ unchanged. For the lower-temperature runs a direct Gibbs sum over energies through $4$ estimates the mean. Bounding the omitted part by the partition function of unconstrained edge differences at reference inverse temperature $6$ limits the omitted contribution to $1.50\times10^{-9}$ at $b=14$ and the induced change in the $b=13$ correlation to less than $6.3\times10^{-8}$ under the corresponding bound.

The primary $L=10$ runs have $10\,240$ trajectories per layout at $b=0.15$ and $20\,480$ per layout at $b=14$. Pointwise normal intervals for the phase correlation use the within-position variances. For the four planned sign tests (decay at $b=0.15$, decay at $b=14$, and the two $b=14$ endpoint differences at $u=2$ and $460$), the normal intervals use a Bonferroni correction over the four contrasts. The log-decay windows at $b=0.15$ and $b=14$ are $t\in[4,12]$ and $u\in[140,460]$, respectively, and the variances of their rates include the covariance of the two endpoints on the same paths.

For the three-temperature comparison, we fixed the time grid and the predicted root $u_*=111.445845684$ before running any trajectories for that comparison. It used independent batches at $b=13,14,16$, with $30\,720$, $71\,680$, and $40\,960$ trajectories per layout. Differences across layouts add the within-position covariance contributions of the two independent samples. Differences between temperatures likewise use independent batches. The simultaneous normal-approximation band covers 51 nonzero time-point contrasts and three between-temperature contrasts at $u_*$. A simulated Gaussian maximum over these standardized errors ($100\,000$ draws) determines the simultaneous multiplier $3.018915$, using the empirical covariance to retain correlations among the time points of one trajectory. This gives the crossing brackets $(65,145)$, $(90,135)$, and $(90,160)$. The Bonferroni counterparts are $(65,160)$, $(90,145)$, and $(85,160)$. The brackets use endpoints with opposite signs at simultaneous $95\%$ confidence. Interpolated crossing times use piecewise-linear interpolation of the sample means.

At $u_*$ the common limiting correlation is $C^{(0)}(u_*)=0.550682$. In order of increasing $b=13,14,16$, the mean of the two measured correlations lies below this value by $0.01175$, $0.00359$, and $0.00150$. The simultaneous $95\%$ intervals for $(C_T(u_*)+C_U(u_*))/2-C^{(0)}(u_*)$ are
\[
 [-0.01603,-0.00748],\quad [-0.00635,-0.00084],\quad [-0.00513,0.00214].
\]
By $u_*$, the fraction of paths visiting an energy above $L+1$ before first reaching flat is $44.9\%$ (T) and $51.2\%$ (U) at $b=13$. At $b=16$, the fractions are $4.0\%$ and $4.3\%$.

In the primary $b=14$ runs, $C_T$ and $C_U$ are $0.921$ and $0.789$ at $u=2$, and $0.192$ and $0.243$ at $u=460$. The corresponding simultaneous $95\%$ intervals for $C_T-C_U$, in percentage points, are $[12.42,14.04]$ and $[-6.53,-3.73]$. The independent brackets at $b=13,14,16$ in Fig.~\ref{fig:temperature} all contain the prediction $u=111.45$. Pairwise temperature differences in $C_T-C_U$ at the predicted crossing are compatible with zero within the simultaneous intervals.

\begin{figure}[t]
 \centering
 \includegraphics[width=.96\textwidth]{temperature.pdf}
 \caption{Direct test of the reversal in full dynamics on the $10\times10$ torus. (a) Difference between the T and U correlations at three fixed bath temperatures for $q=4$, $w=4$, and $m=1360$. Shading shows simultaneous $95\%$ intervals at the sampled times, joined as a guide to the eye. (b) Time brackets defined by opposite signs of the difference, with sample-mean interpolations shown as dots. The dashed line gives the prediction $u_*=111.45$ from the two-interface generator without fitting to the trajectories. OpenAI GPT-6.2 Sol assisted with the plotting script.}
 \label{fig:temperature}
\end{figure}

\section{Comparison of observables on the same trajectories}\label{sec:phase-readouts}
Tables~\ref{tab:readout} and \ref{tab:control} compare observables on the $20\,480$ trajectories per layout at $b=14$ with the preparation and dynamics fixed. The ensemble of tested readouts includes $m=1360$, all ten individual powers of four, and the survival probability to the first flat state. The signs are assessed with simultaneous $95\%$ Bonferroni intervals over the 24 endpoint contrasts. An unresolved sign is denoted by $?$.

\begin{table}[t]
\caption{Differences between T and U in the two-interface model (model) and from full dynamics at $b=14$ (sim.), using the same $20\,480$ trajectories per layout for all readouts. All differences are in percentage points. The signs reported in this table are resolved at simultaneous $95\%$ confidence, accounting for all 24 contrasts in Table~\ref{tab:control}.}
\label{tab:readout}
\centering
\begin{tabular}{lrrrr}
 & \multicolumn{2}{c}{$u=2$} & \multicolumn{2}{c}{$u=460$}\\
Readout & model & sim. & model & sim.\\
\hline
$W_{1360}$ & $+12.93$ & $+13.23$ & $-4.55$ & $-5.13$\\
$W_{256}$ & $+4.12$ & $+3.59$ & $+2.32$ & $+2.95$\\
$W_{1024}$ & $+8.69$ & $+9.27$ & $+6.55$ & $+5.97$\\
First-flat survival & $+1.98$ & $+2.36$ & $-8.41$ & $-8.69$\\
\end{tabular}

\end{table}

\begin{table}[ht]
\caption{Sign of T minus U when changing the readout at fixed temperature and fixed dynamics.}
\label{tab:control}
\centering
\begin{tabular}{lcc@{\hspace{1.0cm}}lcc}
\hline
Readout & $u=2$ & $u=460$ & Readout & $u=2$ & $u=460$\\
\hline
$W_{1360}$ & $+$ & $-$ & $W_{1024}$ & $+$ & $+$\\
$W_1$ & $?$ & $?$ & $W_{4096}$ & $+$ & $-$\\
$W_4$ & $-$ & $-$ & $W_{16384}$ & $-$ & $-$\\
$W_{16}$ & $+$ & $?$ & $W_{65536}$ & $+$ & $-$\\
$W_{64}$ & $-$ & $-$ & $W_{262144}$ & $-$ & $-$\\
$W_{256}$ & $+$ & $+$ & First-flat survival & $+$ & $-$\\
\hline
\end{tabular}

\end{table}

For first-flat survival, the two T-minus-U differences are $+2.36$ and $-8.69$ percentage points. For $m=256$ they are $+3.59$ and $+2.95$ points on the same trajectories. Two single-power phases have opposite resolved signs at the two endpoints. Every other single-power phase with two resolved signs has the same sign at both endpoints.

Projecting the same interface evolution onto different readouts predicts the signs at the two sampled times (Table~\ref{tab:readout}). The probability of avoiding the first flat state crosses on this time scale, while $W_{256}$ and $W_{1024}$ both favor T at the two observed times. The reduced model predicts later crossings for those phases, near $u=917$ and $2555$, beyond the simulated window. In the two-interface limit, positive weight in the slowest mode of each layout and $\lambda_T>\lambda_U$ make $C_T-C_U$ negative at sufficiently large $u$. For such a readout with positive slow-mode weights and $C_T(0)=C_U(0)$, a positive initial derivative of that difference is therefore sufficient for at least one crossing. The derivative follows by applying the difference of the two generators to the centered phase and averaging as in Eq.~\eqref{eq:corr}.

\section{Phase reversal at lower hopping contrast}\label{sec:phase-contrast}
We retained $q=4$, $L=10$, $w=4$, $m=1360$, and the single-row layouts, and raised the floor to $\eta=0.01$ with $\gamma=0.1$. The fast and slow interface shift rates from the reduced generator are $0.946745$ and $0.163712$, a ratio of about $5.78$. The reduced generator gives contrasts $+0.012101$ and $-0.001491$ at $u=8$ and $20$, with a zero at $13.77086$.

At $b=16$, a preliminary run of $20\,000$ trajectories per layout estimated the variance at both times. Before collecting the larger sample we fixed the two times, the sample size of $500\,000$ per layout ($50\,000$ per starting position), and the interval procedure. The reported estimates use only the larger samples, which had separate random streams from the preliminary run and from each other. For each layout we averaged over starting positions with equal weight and calculated the variance from the within-position sample variances. We added the variances of the two independent layouts and applied a two-sided Bonferroni adjustment across the two times. The measured contrasts are $+0.01094$ at $u=8$ and $-0.00152$ at $u=20$. The simultaneous $95\%$ intervals are $[0.008823,0.013064]$ and $[-0.002417,-0.000619]$. The opposite signs bracket at least one crossing between $u=8$ and $20$, containing the predicted crossing.

\section{Periodic rate patterns at fixed height $L_y=10$}\label{sec:phase-periodic}
Take $L_x=10N_{\rm cell}$ and $L_y=10$ and apply the ten-column rate patterns on the rows $y=0,5$, periodically in $x$. The single-site attempt rate on those rows is $0.1001$ on the fast sites and $0.0001$ on all other sites. The remaining rows have unit rate. Two exchanges per $10\times10$ unit cell change the rates on $4\%$ of the sites. The initial stripe has width four and is uniform in horizontal position. Set $M_L=(4^L-1)/3$ and compute the phase with $m_{L_x}=1360 M_{L_x}/M_{10}$ on $y=0$, one of the two patterned rows. The quotient is an integer and $4^{10}=1\pmod{M_{10}}$, so the local phase increments repeat exactly and the infinite-temperature rates are $N_{\rm cell}$ times those of the ten-column pattern. The phases of a straight stripe depend only on its width and its position modulo ten.

The column and two-column hitting problems in the first-barrier generator use the corresponding row-dependent attempt rates on a ring of length $L_y$. Periodicity of the generator and of the preparation reduces the correlation calculation to the ten positions modulo ten at each width. Table~\ref{tab:periodic-phase} gives the two contrasts and the first sign-changing root found on the scanned grid for the reduced dynamics. The eigenvalue ratio is for the slowest absorbing stripe mode at finite $L_x$.
\begin{table}[htbp]
\centering
\caption{Phase-correlation differences and decay-rate ratios in the periodic first-barrier model at fixed height $L_y=10$. The crossing is the first resolved root on the time grid.}
\label{tab:periodic-phase}
\begin{tabular}{r r r r r}
\hline
$L_x$ & $\lambda_T/\lambda_U$ & $C_T(100)-C_U(100)$ & $C_T(3000)-C_U(3000)$ & Crossing $u$\\
\hline
10 & 1.19435 & $+0.02367$ & $-0.01245$ & 216.77\\
20 & 1.06212 & $+0.04193$ & $-0.00368$ & 2062.33\\
40 & 1.03597 & $+0.04193$ & $-0.00310$ & 2093.35\\
80 & 1.01707 & $+0.04193$ & $-0.00310$ & 2093.35\\
\hline
\end{tabular}
\end{table}

At fixed $L_y$, the generator for $L_x\to\infty$ is defined on $x\bmod10$ and $w\ge2$, with absorption at the lower end. To estimate a finite-time contrast, stop the dynamics at the first visit to width $K$ and use zero readout there. For tori with $L_x\ge K+2$, the finite and infinite stripe generators have identical rates below $K$, so the two processes can be coupled up to that visit. Write $p_S(K,u)$ for its probability by time $u$ under the initial ensemble (counting only hits before collapse). Since $|W_m-1|\le2$, the truncation error in $C_T-C_U$ is at most
\begin{equation}
 \frac{4[p_T(K,u)+p_U(K,u)]}{\mathbb E_{\rm str}|W_m-1|^2}.
\end{equation}
At $K=45$, either layout starts with at most three slow columns in any stripe of width four. A stripe of width $45$ covers at least $26$ slow columns. Reaching $K$ therefore requires at least $23$ outward shifts across slow columns. To bound their rate, cut the arc graph for a slow column according to whether a chosen slow row has flipped. The cut has $2L_y-2$ edges of rate $\eta$, including the edges at the empty and full arcs. The Dirichlet principle bounds the column shift rate by $(2L_y-2)\eta=0.0018$. The two interfaces can make outward shifts across slow columns at total rate at most $0.0036$. By thinning a Poisson clock of this rate, $p_S(45,u)$ is bounded above by the Poisson upper tail at $23$ with mean $\mu=0.0036u$. For $\mu<24$ this tail is at most $\expo^{-\mu}\mu^{23}/[23!(1-\mu/24)]$. Six of the ten initial phases, measured in cycles, lie between $1/4$ and $3/4$, giving $\mathbb E_{\rm str}|W_m-1|^2\ge6/5$. The resulting truncation bounds at $u=2000$ and $2200$ are $1.44\times10^{-5}$ and $6.56\times10^{-5}$, rounded upward. The computed differences at $K=45$ are $+5.262\times10^{-4}$ and $-5.416\times10^{-4}$, respectively. These signs locate a crossing in the infinite-width generator between $u=2000$ and $2200$ at fixed height in the low-temperature limit.

In the same first-barrier model, we assigned the fast or slow rate to each \emph{entire} column and kept the same readout and preparation. For $L_y=10$ and $L_x=40,80$, the contrast is positive at $u=100$ and $3000$ and has no resolved sign change on a grid of 420 logarithmically spaced times in $[10^{-3},30000]$.
\section{Earliest loss in physical time}\label{sec:physical-short-time}
The full lattice has $L\geq3$ and ordinary and composite moves as specified in the main text. Let $1\leq w<L$, $k=\min(w,L-w)$, and $m=kL$. Fix $0\leq b<\infty$. Write $\gamma_x$ for the positive, finite single-site attempt rate on the patterned row, with the same attempt rate for both signs of each move and unit ordinary rates elsewhere. Start from the height-one stripe in a height-zero background, with its starting column uniform. Define $M_k(\gamma)=L^{-1}\sum_x\prod_{j=0}^{k-1}\gamma_{x+j}$.

Lift a trajectory to integer heights before taking the quotient by a common height shift. A flat endpoint is a constant height $c$. For $c=0$ or $1$ the required displacement vector $d$ has entries in $\{-1,0,1\}$. If there are $N$ jumps, let $s$ and $v$ be the vectors of signed net single-site and composite jumps, and let $P$ translate entries to their right neighbors. Then $d=s+qv-Pv$, and
\begin{equation}
 N\geq \|s\|_1+\|v\|_1
 \geq \|d-qv\|_1
 \geq \|d\|_1+(q-2)\|v\|_1 .
\end{equation}
The last step follows coordinatewise since $|d_i|\leq1$. Equality at $N=\|d\|_1$ requires $v=0$ and excludes cancelling jumps. If $c\notin\{0,1\}$, each site requires a displacement in the same direction. Each signed jump can change at most one site in that direction, so reaching $c$ takes at least $L^2$ jumps. The shortest routes to flat therefore consist of the $m$ single-site updates of the narrower region, in any order. At half width there are two disjoint families of shortest paths.

For a fixed region and order $\sigma$, the attempt-rate product is the product of the $k$ rates in the region on the patterned row. The acceptance factors multiply to $\exp[-b\sum_{r=1}^{m}(\Delta E_{\sigma,r})_+]$, where $z_+=\max(0,z)$. The leading time factor is the ordered simplex volume $t^m/m!$. At fixed parameters the total signed proposal rate is uniformly bounded over configurations. The correction from holding factors on an $m$-jump path and the probability of at least $m+1$ jumps are both $O(t^{m+1})$. Thus
\begin{equation}
 K_{L,k,b}=\frac{1}{m!}\sum_{\sigma}\exp[-b\textstyle\sum_{r=1}^{m}(\Delta E_{\sigma,r})_+]
\end{equation}
is the positive coefficient in the main text. Translations and $h\mapsto1-h$ show that it is the same for each location and either removal direction. Averaging the rate products over the starting position yields $M_k(\gamma)$. The half-width factor counts the two target heights.

For a swap from $(f,\ell)$ to $(\ell,f)$ at $i,i+1$, $f>\ell$, the difference after the swap is
\begin{equation}
 L\,\Delta M_k=(f-\ell)\left(\prod_{j=2}^{k}\gamma_{i+j}
                         -\prod_{j=1}^{k-1}\gamma_{i-j}\right).
 \label{eq:window-swap}
\end{equation}
Only the windows ending at $i$ and starting at $i+1$ contain exactly one exchanged site. For binary rates the sign is therefore set by which side has more fast sites, with empty products equal to one.

\paragraph*{Extremal binary layouts.}
Let $F$ be the number of fast sites, let $n_x$ count them in a length-$k$ window, and put $r=f/\ell>1$. Then $M_k=\ell^k L^{-1}\sum_x r^{n_x}$ and $\sum_x n_x=kF$. Strict convexity gives a minimum when the counts differ by at most one. Such a layout is realized by putting a fast site at $i$ when $\lfloor(i+1)F/L\rfloor-\lfloor iF/L\rfloor=1$. Summing this difference over a window gives the required floor or ceiling of $kF/L$.

For the maximum, let $N_j$ count windows with $n_x=j$, and let $N_j^*$ refer to the contiguous block of fast sites. The allowed extremes are $j_{\min}=\max(0,k+F-L)$ and $j_{\max}=\min(k,F)$. Sliding a window past the two ends of the block gives $N_j^*=2$ at every interior value $j_{\min}<j<j_{\max}$, with the other counts at the endpoints. For any arrangement, the cyclic walk of window counts changes by at most one per step. Each value strictly between its attained minimum and maximum therefore occurs at least twice. Hence the positive entries of $N_j-N_j^*$ lie in one segment with no negative entries inside it. This difference has zero mass and zero first moment. Subtract from $r^j$ its secant through the first and last positive entries (or a tangent if there is just one). The difference from that line is nonpositive on the segment and nonnegative outside. It follows that $\sum_j (N_j-N_j^*)r^j\leq0$. The cases of a constant row or $k=1$ follow directly from the formula for $M_k$.

\section{The width-four example on the two time scales}\label{sec:third-reversal}
The fast sets are $A_*=\{0,1,2,4\}$ and $B_*=\{0,1,3,4\}$ at $L=10$, $w=4$, $\eta=10^{-4}$ and $\gamma=0.1$. From Eq.~\eqref{eq:window-swap} the window-product difference is $f\ell(f-\ell)^2/10=1.001\times10^{-8}$, with $f=\eta+\gamma$ and $\ell=\eta$. Thus the full-lattice survival difference begins with a strictly negative term of order $t^{40}$ for each fixed finite $b$.

Let $\kappa_i$ be the edge shift rate across column $i$, and let $m_i$ be the absorption rate from the width-two stripe in columns $i,i+1$. In the edge generator the first loss from width four uses two contractions and a final absorption. The four possible sequences of left and right contractions give the coefficient of $u^3$ in each survival curve as
\begin{equation}
 -\frac{1}{6L}\sum_i\left(\kappa_i\kappa_{i+1}m_{i+2}
       +2\kappa_i\kappa_{i+3}m_{i+1}+\kappa_{i+2}\kappa_{i+3}m_i\right).
\end{equation}
Put $\kappa_0^{\rm s}$ and $\kappa_1^{\rm f}$ for the slow- and fast-column shift rates and $m_{00},m_{01},m_{11}$ for the rates of the three narrow-column pairs. With $k_0=\kappa_0^{\rm s}$ and $k_1=\kappa_1^{\rm f}$, the coefficient for $A_*$ minus $B_*$ is
\begin{equation}
 \frac{k_1-k_0}{60}\left[k_1(m_{00}+m_{01})+k_0(3m_{01}-5m_{11})\right].
\end{equation}
It lies in $[0.281973773,0.281973774]$. Table~\ref{tab:triple-edge} encloses the survival differences at three activated times in the first-barrier model.

\begin{table}[htbp]
\centering
\caption{Width-four $A_*$ minus $B_*$ differences in the edge model. Differences are in percentage points. The interval bounds enclose numerical error in the generator and its propagation.}
\label{tab:triple-edge}
\begin{tabular}{rrl}
\hline
$u$ & Spectral value & Numerical enclosure\\
\hline
4 & $+4.127339093$ & $[+4.127306,\,+4.127373]$\\
175 & $-0.284977679$ & $[-0.286424,\,-0.283531]$\\
1000 & $+0.125713196$ & $[+0.117451,\,+0.133976]$\\
\hline
\end{tabular}
\end{table}

The intervals use two steps. First, on each finite symmetric barrier graph write the integer Dirichlet system as $\mathcal D \xi=v$ and denote the return-boundary vector by $u_0$, so $\mathcal D\mathbf{1}=u_0+v$. Each component has an exit, and the exact solution lies in $[0,1]$. The scalar rate error for a rational approximate solution $\hat\xi$ is at most the $\ell^1$ residual divided by the rate-unit conversion, since $\mathcal D^{-1}u_0=\mathbf{1}-\xi$. Including rounding of the rates, the five effective rates have absolute errors below $4.5900\times10^{-9}$. Second, uniformization at rate $16$ gives a substochastic matrix for the rounded generator. Integer propagation bounds the accumulation of state-vector rounding errors. A geometric bound controls the remaining Poisson mass after truncating at twice its mode. Contractivity of evolution under the two transient generators bounds the effect of the rate errors during propagation. The reproducibility archive gives the integer scales and the outward rounding of the enclosures.

To transfer signs to the lattice, fix $L=10$ and take $b\to\infty$ at each fixed positive $u$. The trace clock and the final exit argument in Sec.~\ref{sec:generator} apply to both layouts. Hence for all sufficiently large finite $b$, the three positive observation times in Table~\ref{tab:triple-edge} have signs $+,-,+$ in the full lattice. For each such $b$ the physical-time expansion supplies an earlier negative sign. Continuity gives at least three changes of sign. The positive $u^3$ coefficient of the limiting difference gives a positive sign at every sufficiently small fixed $u>0$. Taking $b$ large again puts the first reversal before that arbitrarily small activated time.

\section{Sign changes from successive Poisson arrivals}\label{sec:poisson-clock}
For a bounded continuous survival difference $D(u)$ on $(0,\infty)$, let $V(D)$ be the largest number of strict sign alternations across increasing positive times, allowing $+\infty$. Zero values are omitted. Denote the $n$th arrival of an independent Poisson clock of rate $a>0$ by $T_{n,a}$ and set
\begin{equation}
 D_n(a)=\mathbb E[D(T_{n,a})]=
 \int_0^\infty\frac{a^n u^{n-1}\expo^{-au}}{(n-1)!}\,D(u)\,\mathrm{d}u .
\end{equation}
The sequence satisfies
\begin{equation}
 V((D_n(a))_{n\geq1})\leq V(D),\qquad
 \lim_{a\to\infty}V((D_n(a))_{n\geq1})=V(D).
 \label{eq:clock-sign-count}
\end{equation}

For the first inequality, the same proof works for continuous functions that grow at most polynomially. Set $\mu_j=\int_0^\infty u^j \expo^{-au}D(u)\,\mathrm{d}u$. Its sign is that of $D_{j+1}(a)$. Induct on the finite value $m=V(D)$. The case $m=0$ follows from nonnegative weights. If $m>0$, choose $c>0$ at the first change between nonzero sign blocks, using any point in a zero interval separating them. The function $(u-c)D(u)$ has $m-1$ alternations. Its moments are $\mu_{j+1}-c\mu_j$, with the signs of consecutive differences of $\mu_j/c^j$. If $(\mu_j)$ had $m+1$ alternations, between each pair of successive selected values one could select a consecutive difference with the sign of the later value. Those differences would have $m$ alternations, contradicting the induction statement for the moments of $(u-c)D(u)$. The first inequality is automatic when $V(D)$ is infinite.

For the second assertion, choose any finite ordered set of times $u_i>0$ with strict alternating signs. With $n_i=\lceil a u_i\rceil$, the $n_i$ are distinct and ordered for all sufficiently large $a$. The Erlang variables $T_{n_i,a}$ have means tending to $u_i$ and variances tending to zero. Bounded continuity gives $D_{n_i}(a)\to D(u_i)$ and all the selected signs persist for sufficiently large $a$. Consequently, if $V(D)$ is finite the entire count is recovered at large $a$ from the complete sequence. If $V(D)$ is infinite, every fixed finite lower bound holds at large $a$.

For the transient generator $Q_s$, integration over one exponential waiting time yields $a(aI-Q_s)^{-1}$. Independence of the interarrival times gives the matrix power in the main text. Table~\ref{tab:poisson-examples} illustrates the procedure at $a=10$ for three width-three stripes. The values come from both spectral propagation and linear solves followed by matrix powers. The two floating-point routes agree within $3.0\times10^{-13}$ in survival probability. At $L=8$ the sampled means agree with the all-time ordering proved in Sec.~\ref{sec:motif}. The mean arrival time is $n/a$.

\begin{table}[htbp]
\centering
\caption{Poisson-clock comparisons at $a=10$. Each group has fast columns $A/B$ as shown. Differences $D_n$ are in percentage points.}
\label{tab:poisson-examples}
\begin{tabular}{rrrr}
\hline
$L$ & Fast columns $A/B$ & $n$ & $D_n$\\
\hline
10 & $0136/0137$ & 10 & $+0.14882$\\
 & & 80 & $-1.21364$\\
 & & 7200 & $+0.76058$\\
15 & $3459/2459$ & 1 & $-0.00825$\\
 & & 30 & $+3.65536$\\
 & & 750 & $-0.12186$\\
 & & 3500 & $+0.03653$\\
 & & 9000 & $-0.25513$\\
8 & $3457/2457$ & 1 & $-0.10770$\\
 & & 30 & $-4.92338$\\
 & & 750 & $-19.02796$\\
 & & 3500 & $-6.83063$\\
 & & 9000 & $-0.88020$\\
\hline
\end{tabular}
\end{table}

\clearpage
\endgroup

\clearpage
\noindent\textit{Public preprint and associated materials:} \url{https://doi.org/10.5281/zenodo.25603593}. The text and supplementary analyses above are compiled from the corresponding source files.
\end{document}